\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\bits}{\{0,1\}}
\newcommand{\ter}{\{-1,0,1\}}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\im}{im}
\title{Short relations and singular completions of symmetric Bernoulli matrices}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Let $A_N$ be symmetric with independent fair bits on and above the
diagonal, and put $D=\sqrt{N/\log_2 N}$. Call a vector dense if it
has at least $N/1000$ nonzero coordinates. For every fixed $b>0$
and positive integer $h$, we prove that the probability that some
dense support-minimal kernel vector satisfies at least $C_{b,h}D$
disjoint ternary relations of length at most $h$ is at most $2^{-bN}$.
For both bits and signs, after conditioning on $O(\log N)$ columns,
we bound the probability that some dense minimal kernel vector
restricts to a prescribed subspace of codimension $d$ on the remaining
coordinates by $2^{-(\kappa-o(1))d^2}$, where
$\kappa=\tfrac12\log_2(\pi/2)$ and $\log N=o(d)$, $d=o(N/D)$.
With probability at most $2^{-N-\Omega(N/D)}$, $A_N$ and some
matrix obtained by flipping $1\le t<N/2$ diagonal bits both have
one-dimensional kernels with full-support generators agreeing on
at least $t+C_0D$ coordinates after rescaling.
For symmetric signs of order $n$ we prove the singularity lower
bound $(1-o(1))n^2 2^{-n}$. We reduce the matching upper bound in
order of magnitude to a weighted count of singular completions
and prove separation and size estimates for classes of completions.
The unrestricted upper bound remains open.
\end{abstract}


\section{Introduction}

Let $M_n$ be a symmetric matrix whose entries on and above the
diagonal are independent uniform signs. Two equal or opposite rows
force singularity. The conjecture discussed by Campos, Mattos,
Morris and Morrison \cite[p.~1 of the preprint]{CMMM} is that
these events give the right order of magnitude,
\[
 \Pr(\det M_n=0)=\Theta(n^2 2^{-n}).
\]
Campos, Jenssen, Michelen and Sahasrabudhe \cite[Theorem~1.1]{CJMS}
proved an exponential upper bound. The sharp exponential rate
$2^{-n+o(n)}$ was obtained by OpenAI \cite[Theorem~1.1]{OpenAI}.
The factor hidden in $2^{o(n)}$ remains the issue. We study which
kernel vectors can still contribute at the scale $n^2 2^{-n}$.

\subsection{Kernel vectors and relations}

Write $A_N$ for the symmetric matrix with independent uniform entries
in $\bits$ on and above the diagonal, and set $P_N=\Pr(\det A_N=0)$.
We use base-two logarithms and write
\[
 [N]=\{1,\ldots,N\},\qquad
 g=g_N=\sqrt{N\log N},\qquad D=D_N=\sqrt{N/\log N},
 \quad \kappa=\tfrac12\log(\pi/2).
\]
Thus $gD=N$. We take kernels over $\R$ unless a field is specified.
A vector in $\R^N$ is \emph{dense} if it has at least $N/1000$ nonzero
coordinates. A kernel vector is \emph{minimal} if it is nonzero and
no nonzero kernel vector has strictly smaller support under inclusion.
A \emph{relation} of $x$ is a nonzero vector $a\in\ter^N$ with
$a\tr x=0$. Its length is $|\supp a|$, and a family of relations is
disjoint if their supports are pairwise disjoint.

\begin{theorem}\label{short}
For $n\ge2$ we have $\Pr(\det M_n=0)=P_{n-1}$, and as $n\to\infty$,
\[
 \Pr(\det M_n=0)\ge(1-o(1))n^2 2^{-n}.
\]
For fixed $b>0$ and integer $h\ge1$ there exists $C_{b,h}$ such that,
for large $N$, the probability that some dense minimal vector in
$\ker A_N$ has at least $C_{b,h}D$ disjoint relations of length at most
$h$ is at most $2^{-bN}$. For $h=2$ this includes vectors with at most
$N-2C_{b,2}D$ distinct nonzero absolute coordinate values.
\end{theorem}

The short relations in Theorem~\ref{short} may depend on the whole
matrix. We will also need an estimate for a fixed system of arbitrary
real linear constraints. Conditioning on columns always includes the
reflected entries in the corresponding rows. The remaining principal
square has the original distribution at its smaller order.

\begin{theorem}\label{space}
In either model of order $N$, fix $F\subseteq[N]$ with
$|F|=O(\log N)$ and condition on any possible values of the columns
indexed by $F$. Let $V\subseteq\R^{[N]\setminus F}$ be a linear
subspace of codimension $d$, where
\[
 \log N=o(d),\qquad d=o(g).
\]
The conditional probability that some dense minimal kernel vector $x$
satisfies $x_{[N]\setminus F}\in V$ is at most
$2^{-(\kappa-o(1))d^2}$. For any fixed implied constant in the
bound on $|F|$, the estimate is uniform in $F$, the column values
and $V$. In particular, $V$ may be chosen as a function of
the conditioned columns.
\end{theorem}

For $F=\varnothing$ and $d=o(\sqrt N)$ the exponential singularity
estimate of \cite{CJMS} and the transfer in Theorem~\ref{short}
already give a stronger bound. In the range $\sqrt N=o(d)$ and
$d=o(g)$ the exponent in Theorem~\ref{space} is superlinear in $N$.
At $d$ of order $\sqrt N$, the constant $\kappa$ will allow us to
sum over exponentially many subspaces.

\subsection{Diagonal changes and singular completions}

Call a symmetric bit matrix a \emph{full endpoint} if its kernel is a
line with full-support generator $x$.

\begin{theorem}\label{diag}
For some absolute $C_0$ the following event has probability at most
$2^{-N-\Omega(g)}$. The matrix $A_N$ is a full endpoint and flipping
some $t$ diagonal bits, $1\le t<N/2$, gives another full endpoint
whose generator agrees with $x$ on at least $t+C_0D$ coordinates
after multiplication by a nonzero scalar.
\end{theorem}

For independent fair bits $\xi_i$ write
\[
 \rho_J(x)=\max_{u\in\R}\Pr\left(\sum_{i\in J}\xi_i x_i=u\right),
 \qquad \rho(x)=\rho_{[N]}(x).
\]
Fix constants $C_{3,4}$ and $C_0$ as in Theorems~\ref{short}
and~\ref{diag}. Retain a full endpoint if it has no partner as in
Theorem~\ref{diag} and satisfies the following conditions.
\begin{enumerate}
\item Every disjoint family of relations of length at most four has
size less than $C_{3,4}D$.
\item $\rho(x)\le 2^{-g/2000}$.
\item The relations of length at most $\lfloor\sqrt N/\log N\rfloor$
span a space of dimension less than $\lceil4\sqrt N\rceil$.
\end{enumerate}
These conditions are invariant under rescaling the generator and
under simultaneous permutation of rows and columns. Let $R_N$ be the
retention probability. For invertible $B=A_{N-1}$
count $z\in\bits^{N-1}$ if $v=B^{-1}z$ and $a=z\tr v$ satisfy
\[
 \|v\|_\infty\le1,\qquad a\in\bits,\qquad
 \begin{pmatrix}B&z\\ z\tr&a\end{pmatrix}\text{ is retained}.
\]
For invertible $B$ put
\[
 \omega(B,z)=\frac{1}{1+|\{i:|v_i|=1\}|}
 \quad\text{for counted }z,\qquad
 W_*(B)=\sum_{z\text{ counted}}\omega(B,z).
\]
Give all other columns weight zero and set $W_*(B)=0$ for singular $B$.

\begin{theorem}\label{weight}
We have
\begin{align}
 R_N&=N2^{-N}\E W_*(B),\label{id}\\
 P_N&\le R_N+O(N^2 2^{-N})+2^{-\Omega(g)}(P_{N-1}+P_{N-2}).\label{rec}
\end{align}
After discarding counted columns of total expected weight at most
$2^{-\Omega(g)}$, the remaining $v$'s for every invertible $B$ partition
into classes of size at most $\lceil3\log N\rceil+1$. Two vectors differ
on at most eight coordinates within classes and agree on fewer than $CD$
across classes, for an absolute $C$. Moreover,
\[
 \Pr(\det M_n=0)=O(n^2 2^{-n})\quad\Longleftrightarrow\quad
 \E W_*(B)=O(N).
\]
\end{theorem}

The passage to corank one and the conditions on $v$ and $a$ come
from \cite[Lemmas~2.4 and 2.5]{OpenAI}. The weight divides the
contribution of each matrix equally among the largest coordinates
of its kernel generator. The small coefficient of the preceding
probabilities in \eqref{rec} allows induction at the polynomial scale.
The expected number of surviving classes remains uncontrolled.

\subsection{Proof strategy}

Exposing the rows of a symmetric matrix in reverse order leaves a
shorter initial segment of independent entries at each step. For a
fixed modular vector, Fourier inversion therefore bounds the probability
of a prescribed output by a product over successive prefixes of the
vector. In Section~\ref{mod} we sum these products over the possible
vectors. Appending a nonzero coordinate is particularly restrictive
when the current Fourier sum is large. Section~\ref{sec:constraints}
uses this estimate twice, first to prove Theorem~\ref{space} and then
to bound the concentration of random sums for vectors satisfying
many ternary output constraints.

A direct application of Theorem~\ref{space} with $d$ of order $D$
would give an exponent of order $N/\log N$. To reach an arbitrary
multiple of $N$ in Theorem~\ref{short}, we use disjointness.
In Section~\ref{sec:relations} we compress the matrix to the common
orthogonal complement of the proposed relations. The compression
leaves independent choices in the original matrix. A small number
of groups of these choices determine a candidate kernel line, and
each remaining suitable group tests the line with probability at
most $2^{-\Omega_h(g)}$.

Section~\ref{sec:diagonal} treats diagonal changes by studying the
support of the difference of two generators. The same support
estimates control differences of inverse images in the completion
problem. Sections~\ref{sec:weight} and~\ref{sec:classes} prove
Theorem~\ref{weight}. Section~\ref{sec:open} gives a sufficient
condition for the remaining bound in terms of pairs of diagonals.

\section{Preliminaries}

\begin{proof}[Transfer and lower bound in Theorem~\ref{short}]
As in \cite[Lemma~2.1]{OpenAI}, multiply $M_n$ by $\epsilon=M_{11}$
and conjugate by the diagonal signs $1,\epsilon M_{12},\ldots,\epsilon M_{1n}$.
The first row and column become ones. Given the old first row, the
remaining square still has the symmetric sign law. Subtracting row one
from every other row leaves the first column equal to $e_1$ and
a lower square distributed as $-2A_{n-1}$. Expanding along this
column gives $\Pr(\det M_n=0)=P_{n-1}$.

Two specified rows of $A_N$ coincide with probability $2^{-N}$, since
there are $N-2$ exterior comparisons and three internal bits that must
coincide. For distinct pairs, even overlapping ones, both comparisons
hold with probability $1/4$ independently at each outside index.
There are at least $N-4$ such indices. Inclusion--exclusion gives
\[
 P_N\ge\binom N2 2^{-N}-N^4 4^{4-N}.
\]
At $N=n-1$ the first term is
$(n-1)(n-2)2^{-n}$ and the second is $o(n^2 2^{-n})$.
\end{proof}

\subsection{Concentration and exterior rows}

We use three elementary bounds. First, a random vector with independent
coordinates of largest atom at most $1/2$ lies in an affine space of
codimension $j$ with probability at most $2^{-j}$. Indeed, after one
fixes the free coordinates, each of the $j$ remaining coordinates must
take a prescribed value. Secondly, for all large $N$ we have
\begin{equation}\label{smallsets}
 \sum_{s\le N/1000}\binom Ns\le 2^{0.012N}.
\end{equation}
This follows from $\binom Ns\le(eN/s)^s$ and
$\log(1000e)/1000<0.012$.

Finally, the largest atom of a sum of independent fair bits with $s$
nonzero real weights is at most
\[
 p_s=2^{-s}\binom{s}{\lfloor s/2\rfloor},\qquad
 p_{2j-1}=p_{2j}=\prod_{i=1}^j(1-1/(2i))\le(j+1)^{-1/2}.
\]
The product bound follows by comparison with the harmonic sum.
Complementing bits at negative weights reduces the atom estimate to
positive weights. The subsets giving a fixed sum form an antichain,
so a maximal chain obtained from a random permutation meets at most
one of them. A given subset of size $j$ occurs on the chain with
probability $\binom sj^{-1}\ge\binom{s}{\lfloor s/2\rfloor}^{-1}$,
which proves the estimate.

For sets of indices $I,S$ we write $A_{I,S}$ for the indicated
submatrix of $A=A_N$. A row is exterior to $S$ if its index lies
outside $S$. We will repeatedly use the following consequence of
independence on the rectangle of exterior rows.

\begin{lemma}\label{lem:ext}
Let $|S|=s\ge1$ and let $I$ consist of $\ell\ge s-1$ specified
exterior rows. Then
\begin{equation}\label{ext}
 \Pr\bigl(\exists x:\ \supp x=S,\ (Ax)_I=0\bigr)
 \le p_s^{\ell-s+1}\sum_{j=0}^{s-1}\binom Nj .
\end{equation}
\end{lemma}
\begin{proof}
On the event in question, $A_{I,S}$ has a row basis of size $j<s$.
For each proposed basis expose just those rows on $S$. Choose a
full-support vector in their common kernel by a fixed rule, rejecting
the choice if none exists. Whenever the proposed rows span and the
event occurs, this vector passes the remaining $\ell-j$ tests.
Dropping the spanning condition leaves independent tests with success
probability at most $p_s$ each. Summing over the proposed bases gives
\eqref{ext}.
\end{proof}

\section{Fourier estimates for successive prefixes}\label{mod}

Campos, Jenssen, Michelen and Sahasrabudhe
\cite[Theorems~2 and 4 of the preprint]{CJMSrevisited} use modular
concentration to constrain the possible coefficient vectors of a
random sum. We study the sequence of sums obtained by
reading the coefficients in order. Exposing a symmetric matrix one
row at a time in reverse order gives one Fourier bound per prefix.
Our main estimate controls the sum of the resulting products over
all words. The mean $2/\pi$ of the absolute cosine determines the
constant in Theorem~\ref{space}.

\subsection{Choice of field}

For the modular arguments take $\log N=o(q)$, $q=O(g)$, and draw
a prime uniformly from the interval
\begin{equation}\label{eq:prime}
 2^q\le p\le2m,\qquad m=\lceil N^3 2^q\rceil .
\end{equation}
Any specified polynomial number of nonzero integers of polynomial bit
length all stay nonzero modulo $p$ with probability $1-o(1)$.
To see this, the exponent of a prime $\ell$ in $\binom{2m}m$ is
$\sum_{i\ge1}(\lfloor2m/\ell^i\rfloor-2\lfloor m/\ell^i\rfloor)$.
Each summand is zero or one, so each prime contributes a power at most
$2m$. Since $\binom{2m}m\ge4^m/(2m+1)$, there are at least
$(2m-\log(2m+1))/\log(2m)$ primes up to $2m$. Subtracting $2^q$
still leaves more than every fixed power of $N$, whereas each
specified integer forbids at most its bit length in primes.

\subsection{A transition estimate}

For a word $u$ over $\Fp$, including the empty word, put
\begin{align*}
 f(t)&=|\cos(\pi t/p)|, & F_u(t)&=\prod_{a\in u}f(at),\\
 R(u)&=p^{-1}\sum_{t\in\Fp}F_u(t), & L(u)&=\log(pR(u)).
\end{align*}
The product includes repetitions. Fourier inversion on $\Fp$ bounds
each atom of a fair-bit sum with coefficients $u$ by $R(u)$, since
$\big|(1+e^{2\pi iat/p})/2\big|=f(at)$. For signs the absolute
factors are $f(2at)$, and doubling permutes $\Fp$.
The level $L$ starts at $\log p$, is nonincreasing under extension
and stays nonnegative because $F_u(0)=1$.

Fix $c>1/(4\kappa)$, let $K=\lceil20\log N\rceil$, and set
\[
 \Phi(L)=2^{cL^2+KL},\qquad
 H(u,a)=R(ua)\frac{\Phi(L(ua))}{\Phi(L(u))},
\]
where $ua$ denotes appending $a$ to $u$.
The quadratic term controls large levels. The linear term controls
bounded levels without changing the leading exponent in our applications.

\begin{lemma}\label{lem:transition}
For all sufficiently large $N$, uniformly in $u$ and primes in
\eqref{eq:prime}, we have
\begin{equation}\label{eq:transition}
 \sum_{a\ne0}H(u,a)\le C_c L(u)^{-1/2}
 \qquad\text{if } L(u)\ge L_0(c).
\end{equation}
If $u$ has a nonzero letter then $\sum_a H(u,a)\le1$.
Otherwise $H(u,0)=1$ and $\sum_{a\ne0}H(u,a)\le1$.
\end{lemma}

\begin{proof}
Write $L=L(u)$, $L_a=L(ua)$ and
\[
 \mu(t)=2^{-L}F_u(t),\quad Y(a)=\sum_t\mu(t)f(at),\quad r=2^L/p.
\]
Then $\mu$ is a probability measure, $R(ua)=rY(a)$, and
\begin{equation}\label{eq:H}
 H(u,a)=rY(a)^{1+K+c(L+L_a)}.
\end{equation}
The mean $m_p=p^{-1}\sum_t f(t)$ tends to $2/\pi$ by Riemann
summation. For uniform $a$ we claim
\begin{equation}\label{eq:variance}
 \E_a|Y(a)-m_p|^2=O(2^{-L}).
\end{equation}
Indeed, for $\widehat f(j)=p^{-1}\sum_t f(t)e^{-2\pi ijt/p}$
we have
\[
 4\sin^2(\pi j/p)|\widehat f(j)|=O(p^{-2}).
\]
The left side is the absolute Fourier coefficient of the cyclic second
difference. Outside at most three positions whose adjacent intervals meet a cusp
of the absolute cosine, the differences are $O(p^{-2})$ by bounded second
derivative on the unit scale. The exceptional differences are
$O(p^{-1})$ by Lipschitz continuity. Thus
$|\widehat f(j)|=O(|j|^{-2})$ for $0<|j|\le p/2$.
For each such $j$, orthogonality gives
\[
 \E_a\left|\sum_t\mu(t)e^{2\pi ijat/p}\right|^2
   =\sum_t\mu(t)^2\le2^{-L}.
\]
The $j=0$ term in the Fourier expansion of $f$ contributes $m_p$ to
$Y(a)$. Applying the $L^2$ triangle inequality to the remaining terms
gives
\[
 \bigl(\E_a|Y(a)-m_p|^2\bigr)^{1/2}
 \le 2^{-L/2}\sum_{j\ne0}|\widehat f(j)|=O(2^{-L/2}),
\]
as claimed.

Choose $2/\pi<\beta<1$ and $0<\epsilon<1$ with
$c(2-\epsilon)\log(1/\beta)>1$. This is possible since
$2c\log(\pi/2)=4c\kappa>1$.
For $L_a<(1-\epsilon)L$ the sum of the $H(u,a)$ is at most
$2^{L-c\epsilon L^2}$, since $L^2-L_a^2\ge\epsilon L^2$ and $pr=2^L$.
For the remaining letters with $Y(a)\le\beta$, the sum is at most
$2^L\beta^{c(2-\epsilon)L}$ by \eqref{eq:H}.

We need finer control near $Y=1$. Put $E_s=\{a:Y(a)\ge1-s\}$
and $u_0=1-\beta$. The function $\sqrt{1-f(t)}$ equals
the distance of $e^{\pi it/p}$ from $\{1,-1\}$ divided by
$\sqrt2$. Multiplying nearest signs shows that this distance is
subadditive under addition of arguments, including reduction modulo
$p$. Taking the Euclidean norm with weights $\mu(t)$ proves
subadditivity of $\sqrt{1-Y(a)}$. Hence for $0<s\le u_0$,
\[
 kE_s\subseteq E_{u_0},\qquad k=\lfloor\sqrt{u_0/s}\rfloor ,
\]
where $kE_s$ is a sum of $k$ copies of the set. By
\eqref{eq:variance}, $|E_{u_0}|=O_\beta(p2^{-L})<p$ for large $L$.

We use the Cauchy--Davenport inequality
$|A+B|\ge\min(p,|A|+|B|-1)$ for nonempty subsets of $\Fp$.
Induct on $|B|$, the result being immediate for $|B|=1$ or
$A=\Fp$. Some translate $B+t$ meets $A$ in a nonempty proper
subset of $B+t$, since otherwise $A$ is invariant under translation
by a nonzero difference of elements of $B$. Replace the two sets by
$A\cup(B+t)$ and $B\cap(A-t)$. Their sizes have the same sum and
the second size decreases. The new sumset is contained in the old one,
since for $a'\in B+t$ and $b\in B\cap(A-t)$ we have
$a'+b=(a'-t)+(b+t)\in B+A$. This proves the inequality.

Iteration gives $k(|E_s|-1)+1\le |E_{u_0}|$. Since $0\in E_s$,
\[
 |E_s\setminus\{0\}|\le C_\beta p2^{-L}\sqrt{s}.
\]
For $Q=cL$, \eqref{eq:H} gives $H(u,a)\le r e^{-Q(1-Y(a))}$.
Writing each exponential as its boundary value plus an integral yields
\begin{align*}
 \sum_{a\in E_{u_0}\setminus\{0\}}H(u,a)
 &\le r(|E_{u_0}|-1)e^{-Qu_0}
       +r\int_0^{u_0} Qe^{-Qs}(|E_s|-1)\,ds\\
 &\le C_\beta\left(e^{-Qu_0}
       +\int_0^{u_0}Qe^{-Qs}\sqrt{s}\,ds\right)
 =O_c(L^{-1/2}).
\end{align*}
Together these estimates prove \eqref{eq:transition}. Once $u$
contains a nonzero letter, $H(u,0)=r\le m_p<0.7$. Thus the total
bound holds at large levels, increasing $L_0(c)$ if needed. Before
the first nonzero letter, $L=\log p$ and $r=1$.

It remains to consider $L<L_0(c)$. Write
$\alpha=1-2^{-L}$, the $\mu$-mass away from zero. If $\alpha=0$,
the total is one, since then $r=1/p$ and $Y=1$.
Otherwise write $Y=1-\alpha+\alpha Z$ with
$Z$ the average conditional on $t\ne0$. Convexity and uniformity
of $at$ for fixed $t\ne0$ give
\[
 \E_a\left(\frac{1+Z(a)}2\right)^K
 \le \E_a\left(\frac{1+f(a)}2\right)^K=o(1).
\]
Indeed, off any fixed neighbourhood of zero modulo one for $a/p$,
the base is bounded away from one. If $\alpha\ge1/2$, then
$Y\le(1+Z)/2$ and $\E_a Y^K=o(1)$. For $\alpha<1/2$, interpolate
the convex function $z\mapsto\E_a(1-z+z Z(a))^K$ between $0$ and
$1/2$ to obtain
$\E_a Y^K\le1-2\alpha+2\alpha o(1)\le1-\alpha=2^{-L}$.
In both cases $2^L\E_a Y^K\le1$ for large $N$, as required by
\eqref{eq:H}.
\end{proof}

\subsection{Summing over words}

To sum the bounds of Lemma~\ref{lem:transition}, fix a word length
$m\le N$. For a word $a_1\cdots a_m$ let $u_i=a_1\cdots a_i$, with
$u_0$ empty. Telescoping gives
\begin{equation}\label{eq:tel}
 \prod_{i=1}^m R(u_i)
 \le\Phi(\log p)\prod_{i=1}^m H(u_{i-1},a_i).
\end{equation}
The products of $H$ sum over words to at most
$N+1$, by splitting at the first nonzero letter and including the
all-zero word. If at least $k$ nonzero letters must occur with
preceding level at least $l\to\infty$, the sum is at most
\begin{equation}\label{eq:marked}
 (N+1)2^N(C_c/\sqrt l)^k .
\end{equation}
Indeed, specify $k$ positions in at most $2^N$ ways. At each
specified step apply \eqref{eq:transition} to the current prefix,
including when this step is the first nonzero. If the first nonzero is unmarked, its
nonzero mass is at most one.
Earlier forced zeros have mass one and all later unmarked steps have
total mass at most one. These bounds hold for each history, so
summing successively over extensions requires no independence of
the levels.

\section{Subspaces and concentration under linear constraints}\label{sec:constraints}

\subsection{Reverse exposure}

Fix a modular vector $a_1,\ldots,a_m$ and a prescribed output of a
symmetric bit or sign matrix. Expose the rows from $m$ down to $1$.
At step $i$ the entries in columns $1,\ldots,i$ of row $i$
are fresh, giving the factor $R(u_i)$ of \eqref{eq:tel}.
A prescribed shift in each output does not affect the bound.
Omitting any one equation increases this bound by at most $p$,
since $R(u_i)\ge1/p$.

In particular, writing $H_m$ for the random square and $y$ for a
fixed right-hand side, we have
\begin{equation}\label{eq:reverse}
 \Pr\bigl(H_m(a_1,\ldots,a_m)\tr=y\bigr)
 \le\prod_{i=1}^{m}R(u_i).
\end{equation}

\subsection{The conditional subspace estimate}

\begin{proof}[Proof of Theorem~\ref{space}]
Fix the column data and the subspace $V$ of Theorem~\ref{space}.
On the support of a minimal kernel vector the
kernel of the restricted column matrix is one-dimensional, since two
independent solutions would allow cancellation at a coordinate.
For each such support use an integral generator given by signed
maximal minors of independent rows on the support, with the empty
determinant equal to one. The entries have polynomial bit length
by determinant expansion.

Consider all possible such generators, over all completions of the
column data, whose restrictions belong to $V$. Choose a basis from
their restrictions for the span of those restrictions. This choice is
fixed before the remaining square is sampled. If its dimension is zero,
density precludes success. Otherwise a nonzero maximal minor of the
basis matrix has polynomial bit length. Multiplying each restriction
by this minor expresses it as an integral linear combination of the
basis by Cramer's rule. Thus whenever the minor survives modulo $p$,
all the relevant restrictions lie in a fixed modular subspace, which
we may enlarge to codimension $d$ since the basis has at most
$N-|F|-d$ members. Only the integral vectors and the minor enter
the reduction, so the defining equations of $V$ may have arbitrary
real coefficients.

Set $q=d/(2c)$ and use \eqref{eq:prime}. Choose one witness for
each successful matrix before drawing the prime. Its nonzero entries
and the basis minor survive with probability $1-o(1)$, uniformly
in the matrix. Hence a uniform modular bound for primes preserving
the minor bounds the real probability up to a factor $1+o(1)$,
by averaging the joint event over the matrix and the prime. In
detail, if the real probability is $u$ and the modular upper bound is
$v$ for every prime preserving the minor, the probability of real
success and survival of the selected witness and minor lies between
$(1-o(1))u$ and $v$.

There are $p^{|F|}$ choices of the vector on $F$, each giving a
fixed shift on the unexposed square. Order the coordinates of that
square with free variables of the modular subspace first, followed by
the $d$ dependent variables. This is a simultaneous permutation of
rows and columns, fixed before the square is exposed. We drop the
equations indexed by $F$ and use \eqref{eq:reverse} in this order.
For fixed small $\eta>0$, suppose
the level at the end of the free variables is less than $\eta d$.
Each of the $d$ factors for dependent positions is then at most
$2^{\eta d}/p$, and each free word has just one extension.
Summing over free words using \eqref{eq:tel} gives the upper bound
\[
 p^{|F|}(N+1)\Phi(\log p)(2^{\eta d}/p)^d.
\]
Writing $\lambda=\log p=d/(2c)+O(\log N)$, the logarithm of this
expression is
\begin{align*}
 &c\lambda^2-d\lambda+\eta d^2+(K+|F|)\lambda+\log(N+1)\\
 &\qquad=\bigl(-1/(4c)+\eta\bigr)d^2+O_c(d\log N+\log^2 N).
\end{align*}
Indeed the first two terms are minimised at $\lambda=d/(2c)$.
The error is $o(d^2)$ even when
$d/\log N$ tends to infinity arbitrarily slowly.

In the other case, density and $|F|+d=o(N)$ give at least
$N/2000$ nonzero free letters. All have
preceding level at least $\eta d$. Dropping the dependent tests and
using \eqref{eq:marked} gives a base-two logarithm at most
\[
 O_c(d^2+N)-\Omega(N\log d)=-\omega(d^2).
\]
Indeed $d^2=o(N\log d)$, directly for $d\le N^{1/3}$, and by
$d=o(g)$ for larger $d$. Letting $\eta$ decrease to zero and
then $c$ decrease to $1/(4\kappa)$ gives the claimed exponent.
All estimates were independent of the particular column values,
the subspace and the positions of its free coordinates.
\end{proof}

\subsection{Large atoms under linear constraints}

We next allow a ternary right-hand side and remove the minimality
assumption. The subsets in this lemma can depend on the matrix.
We use $\rho_J$ as defined before Theorem~\ref{weight}.

\begin{lemma}\label{atom}
Fix $0<\delta\le1$ and $H>0$. Choose $\gamma_\delta>0$ with
$16\gamma_\delta^2<\delta/4$. Each of the following conclusions holds
except on an event of probability at most $2^{-\Omega_\delta(N\log N)}$.
\begin{enumerate}
\item Condition on any possible values of at most $H\log N$ columns of
$A_N$, with index set $F$, possibly empty. Simultaneously for all
$x\in\R^N$ and $J\subseteq [N]\setminus F$ we have
\begin{equation}\label{eq:smallatom}
 \rho_J(x)\le 2^{-\gamma_\delta g}
\end{equation}
whenever $|J\cap\supp x|\ge\delta N$ and $A_Nx$ is ternary outside
at most $H\sqrt N$ rows. The probability bound is conditional and
uniform in the fixed data.
\item Without conditioning, \eqref{eq:smallatom} holds with $J=S$
simultaneously for all $I,S$ with $|I|=|S|\ge\delta N$ and all
vectors $x_S$ of full support on $S$ such that $A_{I,S}x_S$ is
ternary.
\end{enumerate}
In particular we may take $\gamma_{1/1000}=1/2000$.
\end{lemma}

\begin{proof}
First transfer a violation to the finite field. Homogenise the
prescribed ternary output $b$ as $bw$, initially with $w=1$.
Impose the zero coordinates of the witness and all equalities between
subset sums in one maximising atom on $J$ (on $S$ in the rectangular
case). These homogeneous equations have bounded integer coefficients.
At most $N+1$ independent equations suffice. Pivot minors and clearing
denominators give an integral basis over $\R$ for the solution space
with entries of polynomial bit length. Take a linear combination with
coefficients from $[2N+2]$. Each coordinate required to be nonzero,
including $w$, forbids at most a $1/(2N+2)$ fraction of these
choices since some basis vector is nonzero there. Thus there is an
integral witness preserving the support and all the equalities.
As in Theorem~\ref{space}, selecting a witness before drawing $p$
preserves its support with probability $1-o(1)$. The equalities
ensure that the modular atom is at least as large as the original one.
No enumeration of the subset-sum equalities is needed, since the modular event asks
only for the resulting atom size.

Take $c=1$ and $q=4\gamma_\delta g$. In the square case put
$J$ first among the unexposed indices. In both cases specify $w$ modulo $p$.
In the square case also specify the coordinates at exposed columns,
which supply fixed shifts. The equations at the exposed indices
may be ignored. We can now use \eqref{eq:reverse}, losing at most
$p$ per omitted row among the unexposed indices.

In the rectangular case order
$S\setminus I$ before $S\cap I$. Write $u_j$
for the prefix of length $j$ in this order and $s=|S|$, $a=|S\setminus I|$.
In reverse order the intersection
rows supply precisely their prefix bounds. The rows of $I\setminus S$
use independent bits between $I\setminus S$ and $S$, disjoint from
those already exposed. There are exactly $a$ such rows, since $|I|=|S|$.
Each supplies $R(x_S)$, where $x_S$ denotes the reduced word.
Thus monotonicity supplies every missing prefix factor, giving
\[
 R(x_S)^a\prod_{j=a+1}^{s}R(u_j)
 \le \prod_{j=1}^{s}R(u_j).
\]

A violation forces level at least $\log p-\gamma_\delta g\ge q/2$
throughout $J$ (throughout $S$ in the rectangular case) by Fourier
inversion and monotonicity. Thus at least $\lceil\delta N\rceil$
nonzero positions qualify for \eqref{eq:marked}. There are $2^{O(N)}$ choices
of sets and ternary values, and the omitted tests and modular choices
give at most $p^{O(\sqrt N)}$. With $l=q/2$, the logarithm of
the resulting bound from \eqref{eq:tel} and \eqref{eq:marked} is at most
\begin{align*}
 &(\log p)^2+K\log p+O(N+\sqrt N\log p)
       +\delta N\log(C_1/\sqrt l)\\
 &\hspace{25mm}=(16\gamma_\delta^2-\delta/4+o(1))N\log N .
\end{align*}
Indeed $\log p=4\gamma_\delta g+O(\log N)$ and $\sqrt N\log p=o(N\log N)$.
Each marked position contributes $-\tfrac12\log l+O(1)$, where
$\log l=(1/2+o(1))\log N$. The coefficient is negative for
the indicated choice of $\gamma_\delta$. For example, taking
$\gamma_\delta=\sqrt{\delta}/16$ works for every $\delta$.
The implicit constant in the exceptional probability may depend on
the fixed choice of $\gamma_\delta$.
\end{proof}

In applying Lemma~\ref{atom}, we add its exceptional probability
separately. Once a candidate vector is determined by the entries
already exposed, its atom bound can be checked before revealing the
entries for the remaining tests. Conditioning on the simultaneous
conclusion of the lemma itself could destroy independence.

\section{Compression and disjoint relations}\label{sec:relations}

\subsection{The kernel of a compression}

Let $P\subseteq G\subseteq[N]$ with $|G|=O(\sqrt N)$. Consider a
fixed linear map $T:\R^{[N]\setminus P}\to\R^N$ which keeps the
coordinates outside $P$ and expresses each coordinate in $P$ as a
linear combination of those in $G\setminus P$. We include $P=G=\varnothing$,
in which case $T$ is the identity.

\begin{lemma}\label{lem:comp}
For every $b>0$ there is $L_b$ such that, for $L_bD\le r=O(\sqrt N)$
and all large $N$,
\begin{equation}\label{comp}
 \Pr\bigl(\dim\ker(T\tr AT)\ge r\bigr)\le 2^{-bN}.
\end{equation}
The constant $L_b$ is independent of the implied constants in the
bounds on $|G|$ and $r$.
\end{lemma}

The stronger estimate $2\exp(-\Omega(Nr))$ follows from Liang, Yu
and Yu \cite[Theorem~1.1]{LYY}. Indeed, conditioning on all entries
touching $P$ leaves a symmetric bit square of order $N-|P|$ plus a
fixed symmetric matrix. The strict upper entries are independent,
have largest atom $1/2$ and are independent of the diagonal.
We give a direct proof of \eqref{comp} using Lemma~\ref{atom}.

\begin{proof}
Write $H=T\tr AT$. If $\dim\ker H\ge r$, some set $F$ of $r$
coordinates projects $\ker H$ onto $\R^F$, by the rank of a basis
matrix. Fix one such candidate $F$ and write
\[
 E=[N]\setminus(P\cup F),\qquad O=E\setminus G,\qquad
 U=H_{E,E},\qquad h_j=H_{E,j}\quad(j\in F).
\]
In the order $E,F$, a lift $(u_j,e_j)\in\ker H$ of each unit
vector $e_j$ requires
\begin{equation}\label{eq:lifts}
 Uu_j=-h_j,\qquad h_k\tr u_j=-H_{kj}\quad(j,k\in F).
\end{equation}
If all the lifts exist, every solution of the first equation
in \eqref{eq:lifts} for $j$ satisfies the remaining equations for
this $j$. Indeed, each $h_k$ belongs to
$\im U=(\ker U)^\perp$, and two solutions differ by an element of
$\ker U$.

Expose all bits except those between $O$ and $F$. Each remaining bit
$A_{ij}$, $i\in O$, $j\in F$, affects only $H_{ij}$ and $H_{ji}$,
with coefficient one, since rows $i,j$ of $T$ are coordinate rows.
Thus $U$, $H_{F,F}$ and $(h_j)_{E\setminus O}$ are fixed. The
vectors $(h_j)_O$ are independent translates of uniform bit vectors.

For each $j$, the probability that the first equation has a solution
with fewer than $N/1000$ nonzeros on $O$ is at most $2^{-0.9N}$.
Indeed, $(h_j)_O$ must lie in one of at most $2^{0.012N}$ spans
of at most $N/1000+|G|$ columns of $U_{O,E}$, by \eqref{smallsets}.
Apply the affine subspace bound in dimension $|O|=N-O(\sqrt N)$.
These events are independent over $j$ given the entries already exposed.

Now expose the first $\lfloor r/2\rfloor$ of the remaining columns.
The probability that all admit such sparse solutions is at most
$2^{-0.9N\lfloor r/2\rfloor}$. Reject if any first equation in this
half is insoluble. Otherwise, outside the sparse case choose the
first $j$ for which no sparse solution exists, and choose $u_j$
from $U,h_j$ alone. The vector $x=T(u_j,e_j)$ has at least $N/1000$
nonzeros on $O$. Moreover, $(Ax)_O=0$ by the first equation, since
$Te_i=e_i$ for $i\in O$. Only $O(\sqrt N)$ rows lie outside $O$.

By Lemma~\ref{atom} we may require $\rho_O(x)\le 2^{-g/2000}$,
adding the exceptional probability separately. This requirement
is measurable now. Each remaining $k$ tests $h_k\tr u_j=-H_{kj}$,
a sum of independent fresh bits with weights $(u_j)_O=x_O$ and a
known shift. These tests are independent and together have probability at most
$2^{-gr/4000}$. There are at most $2^{O(\sqrt N\log N)}$ choices of
$F$. Since $gD=N$, taking $L_b>4000(b+2)$ proves \eqref{comp}.
\end{proof}

\subsection{Independent tests from short relations}

\begin{proof}[Short relations in Theorem~\ref{short}]
Fix $k=\lceil CD\rceil$ candidate relations $a_j$ with disjoint supports
$G_j$ of size at most $h$. There are $2^{O_h(k\log N)}=2^{o(N)}$
choices. Put $G=\bigcup_j G_j$ and eliminate one index $p_j\in G_j$
per equation $a_j\tr x=0$. With $P=\{p_1,\ldots,p_k\}$ this gives
a map $T$ as above with $\im T=\bigcap_j a_j^\perp$. Apply
Lemma~\ref{lem:comp} with $r=\lceil k/4\rceil$ and $C>4L_{b+3}$.
Except with probability at most $2^{-(b+3)N}$ we have
$\dim\ker(T\tr AT)<k/4$.

For each $j$ and $i\notin G$ inspect $A_{G_j,i}$. If it is one of
$(\mathbf1\pm(a_j)_{G_j})/2$, report only membership in this pair
and put $i\in J_j$. Reveal all other entries, respecting reflection.
The hidden choices are independent fair bits given these reports,
since the segments use disjoint entries up to reflection. Switching
from minus to plus changes $A$ by $a_j e_i\tr+e_i a_j\tr$. The reports
therefore determine the compression, by the identity
\[
 T\tr(a_j e_i\tr+e_i a_j\tr)T=0.
\]

Before exposure the membership indicators are independent with means
$2^{1-|G_j|}\ge\tau=2^{1-h}$. Except with probability
$2^{-\Omega_h(Nk)}$, every dense support $S$ satisfies
$|S\cap J_j|\ge\tau N/4000$ for all but fewer than $k/4$ groups.
Indeed $|S\setminus G|\ge N/2000$, so for $X=|S\cap J_j|$,
\[
 \Pr(X<\tau N/4000)\le e^{\tau N/4000}\E e^{-X}
 \le\exp(-(1/2-e^{-1})\tau N/2000).
\]
Multiply for $\lceil k/4\rceil$ specified failures and sum over at most
$2^{N+k}$ choices of support and groups.

Fix a dense support $S$ and suppose the two preceding bounds on
dimension and group counts hold. The known space
\[
 V=\{x\in T(\ker(T\tr AT)):\supp x\subseteq S\}
\]
satisfies $AV\subseteq\ker T\tr=\operatorname{span}\{a_j\}$.
Thus $(Ax)_{p_j}=0$ for all $j$ suffices on $V$. Each equation uses
only its group's bits, as the switch acts on $x$ by $a_j x_i$.
Every kernel vector supported in $S$ and satisfying the proposed
relations belongs to $V$, since its preimage under $T$ lies in the
compressed kernel. If a minimal witness of support
$S$ satisfying these relations exists, the solutions in $V$ form
a line, since two independent solutions allow coordinate cancellation.
Thus $\dim V\ge1$ and some $\dim V-1$ of these equations
determine the line, by rank.

For each proposed determining set expose the bits of its groups. Require a line
with generator $x$ of support $S$. At least $k/2$ unexposed groups
meet the intersection bound. With $\delta=\tau/4000$, require
$\rho_{J_j}(x)\le2^{-\gamma_\delta g}$ for these groups, necessary on
success outside the exception of Lemma~\ref{atom}. Their equations
now test independent sums with weights $(a_j)_{p_j}x_i$ for $i\in J_j$.
Including supports and determining sets gives at most
$2^{N+k-\gamma_\delta gk/2}$ apart from the stated exceptions.
Since $gD=N$, choose
\[
 C>\max\{4L_{b+3},\,2(b+3)/\gamma_\delta\}.
\]
The bound and all exceptions sum to at most $2^{-bN}$ even after
the $2^{o(N)}$ choices of relations. We can take $C_{b,h}=C$.

Zeros give singleton relations and each nonzero absolute value of
multiplicity $l$ gives $\lfloor l/2\rfloor\ge(l-1)/2$ disjoint pairs.
Thus $m$ distinct nonzero absolute values yield at least $(N-m)/2$
disjoint relations of length at most two.
\end{proof}

\section{Diagonal changes}\label{sec:diagonal}

\subsection{Ternary outputs beyond the support size}

A vector of support size $s$ has $s$ free entries. Once sufficiently
many rows impose ternary values on its image, we can determine a
candidate solution and test it on additional independent rows.
The next estimate also applies to the difference of two inverse
images of bit columns.

\begin{lemma}\label{excess}
For fixed $0<\delta\le1$ and $b>0$ there is $C'_{\delta,b}$ such that, except
with probability $2^{-bN}$, every
$w$ of support size $s\ge\delta N$ satisfies
\[
 |\{i:(Aw)_i\in\ter\}|<s+C'_{\delta,b}D .
\]
\end{lemma}
\begin{proof}
Set $r=\lceil LD\rceil$ with $L$ large. Fix support $S$, a set $I$
of $s+2r$ rows and their ternary outputs, assuming $s+2r\le N$.
Write $J=I\cap S$. Except with probability $2^{-(b+7)N}$,
$\rank A_{J,S}\ge |J|-r$. For $|J|\ge\delta N/4$ use \eqref{comp}
on $A_{J,J}$ with the identity map and exponent
$b'=4(b+7)/\delta$. Here $D_{|J|}\le D_N$ for large $N$,
$r=O(\sqrt{|J|})$ and we choose $L\ge L_{b'}$.
Otherwise expose rows on $S\setminus J$ successively. Each lies in
the previous span with conditional probability at most
$2^{2|J|-s}$, since these rows have length $s-|J|$ and their
predecessors span a space of dimension at most $|J|$. Summing over
the possible locations of $r$ rank failures bounds their probability
by $2^{N-r\delta N/2}$.

When the rank bound holds, we can adjoin at most $s-|J|+r$
rows from $I\setminus S$ to $J$ to span all tested row restrictions.
For each proposed choice expose only
these rows and $J$ on $S$. Choose deterministically a full-support
solution there if possible. On a correct choice and consistency it
solves all tested equations, since the outputs obey the same dependencies.
Thus Lemma~\ref{atom} on any $s$ tested rows allows us to require its
atom bound. Keeping this requirement on the candidate, drop the spanning
condition. The number of unexposed exterior rows is at least
\[
 |I|-|J|-(s-|J|+r)=r.
\]
Their entries on $S$ are independent even after reflection, and their
prescribed outputs have joint probability at most $2^{-\gamma_\delta gr}$.
There are at most $2^{3N}3^N$ choices including outputs. Take
$\gamma_\delta L>b+7$ in addition to the rank requirement and set
$C'_{\delta,b}>2L+2$. This gives the claim, which is automatic if
$s+2r>N$.
\end{proof}

\subsection{A conditional bound for a full endpoint}

At any chosen index write
$A=\left(\begin{smallmatrix}B&z\\z\tr&a\end{smallmatrix}\right)$.
If $(u,\alpha)\in\ker A$ with $\alpha\ne0$, then
$z=-Bu/\alpha\in(\ker B)^\perp$. Thus extension by zero identifies
\begin{equation}\label{section}
 \ker B\simeq\ker A\cap\{x:x_{\mathrm{last}}=0\}.
\end{equation}
If $A$ is a full endpoint, this section is trivial, so $B$ is
invertible and $a=z\tr B^{-1}z$.

\begin{lemma}\label{endpoint}
Given any $O(\log N)$ columns, the conditional probability of a full
endpoint is at most $2^{-\Omega(g)}$.
\end{lemma}
\begin{proof}
Delete an index outside the fixed set $F$. Split the free indices of
$B$ into $U,V$ with $|U|=\lfloor N/100\rfloor$. Resample $z_U$
independently, giving border $z+d$. Given $B,a,z_F,z_V$ the two
endpoint events are independent with the same probability. Hence by
Jensen's inequality their joint probability given the original columns
is at least the square of the one-matrix probability.

Two hits require $B$ invertible. Writing $w=B^{-1}d$, we obtain
\[
 0=(z+d)\tr B^{-1}(z+d)-z\tr B^{-1}z=2z\tr w+d\tr w.
\]
Given $B,a$ and both draws on $U$,
only $2z_V\tr w_V$ is random here. If $w_V$ has at least $N/1000$
nonzeros, apply conditional Lemma~\ref{atom} to $Bw=d$ with $J=V$.
Outside its exception this test has probability at most
$2^{-g_{N-1}/2000}$.

Otherwise fix $W\subset V$, $|W|<N/1000$, as the support of $w_V$. On rows
$V\setminus W$ the columns indexed by $U\cup W$ are linearly independent
modulo the fixed column span except with probability
$N2^{|F|+|U|+|W|-|V\setminus W|}$, by exposing independent bit columns
successively. Even summed over $W$ this is exponentially small.
On the complementary event the equations
\[
 B_{V\setminus W,U\cup W}w_{U\cup W}
 =-B_{V\setminus W,F}w_F
\]
force $w_{U\cup W}=0$, whence $d_U\in\im B_{U,F}$.
This requirement is common to all $W$ and has probability at most
$2^{|F|-|U|}$ since independent bit differences have atoms at most
$1/2$. Taking square roots proves the lemma.
\end{proof}

\subsection{Agreement of the two generators}

\begin{proof}[Proof of Theorem~\ref{diag}]
Write $A+\Delta$ for the second matrix with diagonal change supported
on $T$, $|T|=t$. For scaled generators $x,y$ put $w=x-y$, $S=\supp w$.
Then
\[
 Aw=\Delta y,\qquad 1\le s=|S|\le N-t-C_0D,
\]
since $y$ has full support. The agreement set is precisely the complement
of $S$. For $s\ge N/1000$ the $N-t$ zero outputs violate
Lemma~\ref{excess} with $b=3$ and $C_0\ge C'_{1/1000,3}$.
This argument is simultaneous over all changes and scalings.

\smallskip
\noindent\emph{Intermediate supports.}
For $1024\le s<N/1000$ at least $\ell=\lfloor N/2\rfloor-s$
exterior rows annihilate $w$. Apply Lemma~\ref{lem:ext} with at most $2^N$
row sets and $2^{0.024N}$ support and basis choices. Since
$\ell-s+1\ge0.498N$ and $p_s\le1/\sqrt{513}$, the logarithm divided
by $N$ is at most $1.024-0.498\log\sqrt{513}<-1$.

\smallskip
\noindent\emph{Bounded supports.}
For $1\le s<1024$ fix $S$ and the signed change $\Delta$. Condition
only on columns in $S$. On $T\setminus S$ we have
$x_i=y_i=\Delta_{ii} A_{i,S}w_S$. Writing $J=T\setminus S$, this means
\[
 x_J\in\im(\Delta_{J,J}A_{J,S}).
\]
The right-hand side is determined by the conditioned columns and the
specified change, and has dimension at most $s$. Since $|J|\ge t-s$,
$x_{[N]\setminus S}$ lies in a prescribed subspace of codimension at
least $t-2s$. For $t\ge\lceil\log^2 N\rceil$ enlarge it to codimension
$d=\min(t-2s,\lceil4\sqrt N\rceil)$ and apply Theorem~\ref{space}.
At the cap there are at most $N^{1024}$ choices for $S$ and $3^N$
signed changes, giving a total probability at most
$2^{(-16\kappa+\log 3+o(1))N}$, with $16\kappa-\log 3>2$.

Below the cap, including smaller $t$, we use an additional event
$\mathcal E$ that some vector of support $S$ is annihilated outside
$S\cup T$. This event depends only on the conditioned columns. By \eqref{ext} with
$\ell=N-|S\cup T|$ it has probability at most $2^{-N+t+O(\log N)}$.
For any further necessary event $\mathcal H$, we have
\[
 \Pr(\mathcal E\cap\mathcal H)
 =\E\!\left[\mathbf1_{\mathcal E}
        \Pr(\mathcal H\mid A_{[N],S})\right].
\]
For $t<\lceil\log^2 N\rceil$ take $\mathcal H$ to be the full endpoint
event and use the uniform bound of Lemma~\ref{endpoint}. The number
of choices has logarithm
$O(\log^3 N)=o(g)$. For the remaining $t$ below the cap, include the subspace condition
in $\mathcal H$. For some $a>0$ and $0<c'<\kappa$,
Lemma~\ref{endpoint} and Theorem~\ref{space} give
\[
 \Pr(\mathcal H\mid A_{[N],S})
 \le\min\{2^{-ag},2^{-c'd^2}\}\le 2^{-(ag+c'd^2)/2}.
\]
Here $d=t-O(1)$, so $t+\log(N^{1024}\binom Nt2^t)=o(d^2)$.
Theorem~\ref{space} applies uniformly here, since every sequence of
$d$ in $[\lceil\log^2 N\rceil-2048,\lceil4\sqrt N\rceil]$ satisfies
its two growth conditions. Summing over $t$ gives $2^{-N-\Omega(g)}$.
\end{proof}

The case $s=1$ can occur even for two full endpoints. For example,
let $A$ have successive rows
\[
 101110,\quad 000110,\quad 101101,\quad 111111,\quad
 110101,\quad 001111
\]
and form $A'$ by flipping diagonal entries four and five.
The leading principal minor of order five has determinant one in
both matrices. Direct multiplication gives respective kernel generators
\[
 x=(1,-1,-1,-1,1,1)\tr,\qquad
 y=(1,-2,-1,-1,1,1)\tr.
\]
Thus $x-y=e_2$. In particular, full support of both generators
alone places no lower bound greater than one on $s$.

\section{Weighted completions and the recurrence}\label{sec:weight}

We first bound the probability of singularity outside the retained
family. In the case of nullity at least two we need the extra factor
$P_{N-1}$ even for a prescribed zero or duplicate column, since the
bound will be used after another deletion.

\subsection{Deletion and the recurrence}

\begin{proof}[Proof of \eqref{rec}]
Let $E_N$ denote existence of a minimal kernel vector with fewer than
$N/1000$ nonzeros or atom greater than $2^{-g/2000}$. Supports of size
one or two require a zero or duplicate column, an event $Z_N$ of
probability $O(N^2 2^{-N})$, since two nonzero proportional bit
columns are equal. Moreover,
\[
 \Pr(E_N\setminus Z_N)\le 2^{-N-\Omega(N)}.
\]
Indeed, for $3\le s<N/1000$ use \eqref{ext} with $\ell=N-s$,
$p_s\le3/8$, $\ell-s+1\ge0.998N$ and at most $2^{0.024N}$ support
and basis choices. For dense vectors apply Lemma~\ref{atom}.

Write $Q_N=\Pr(\dim\ker A_N\ge2)$. In this event delete a coordinate
nonzero on the kernel. By \eqref{section} the minor is singular.
A minimal vector chosen from the minor alone extends by zero to a
minimal vector, since a smaller support would also lie in the minor.
Outside $E_N$ its atom must be at most $2^{-g/2000}$. For each proposed
deletion check this condition before testing the independent border for
orthogonality. For a fixed index we need only the minor to be singular, the
selected vector to have small atom and the border to annihilate it.
Dropping all other conditions, then summing over indices, gives
\[
 Q_N\le\Pr(E_N\cap\{\dim\ker A_N\ge2\})
          +N2^{-g/2000}P_{N-1}.
\]

A specified zero or duplicate column gives exactly one extension of
each minor deleting that index. In the duplicate case the corner equals
the copied diagonal bit. Row and column subtraction show that the rank
is unchanged. Thus each specification together with nullity at least
two has probability $2^{-N}P_{N-1}$. Consequently
\begin{equation}\label{Q}
 Q_N\le 2^{-N-\Omega(N)}+
 \big(O(N^2 2^{-N})+N2^{-g/2000}\big)P_{N-1}.
\end{equation}

At corank one delete a zero generator coordinate if present. The minor
is singular. If its kernel is a line, a generator chosen from the minor
alone is proportional to the restriction of the original generator.
Thus the same independent border test applies outside $E_N$. Larger nullity of the minor
contributes at most $NQ_{N-1}$.

For full endpoints Theorems~\ref{short} and~\ref{diag} and
Lemma~\ref{atom} cover all exclusions except the relation span.
For $l=\lfloor\sqrt N/\log N\rfloor$ there are at most
$\sum_{j=1}^l2^j\binom Nj\le l(2eN/l)^l\le2^{(1/2+o(1))\sqrt N}$
candidate relations. Each choice of $\lceil4\sqrt N\rceil$ independent
ones places the generator in their common orthogonal complement.
Theorem~\ref{space} bounds the union by
\[
 2^{(2+o(1))N}\,2^{-(16\kappa-o(1))N}
 =2^{(2-16\kappa+o(1))N}=2^{-N-\Omega(N)}.
\]
Putting these cases together gives
\[
 P_N\le R_N+O(N^2 2^{-N})+Q_N+N2^{-g/2000}P_{N-1}+NQ_{N-1}.
\]
Substitution of \eqref{Q} at both orders proves \eqref{rec}, since
$g_{N-1}\sim g_N$ and $\log N=o(g)$.
\end{proof}

\subsection{Ties and the expectation}

\begin{proof}[Proof of \eqref{id} and the equivalence in Theorem~\ref{weight}]
Give each retained matrix unit mass divided equally among the indices
where $|x_i|$ is largest. By permutation invariance the last index
receives expected mass $R_N/N$. When it receives mass, $B$ is invertible
by \eqref{section}. Normalising the last coordinate to $-1$ gives
$(v,-1)$ with $v=B^{-1}z$, $a=z\tr v$ and $\|v\|_\infty\le1$.
Conversely each counted column gives this allocation at its unique
completing corner. With $k$ tied maxima, exactly $k-1$ coordinates of
$v$ have modulus one, so its weight is $1/k$. Each pair $(z,a)$ has
conditional probability $2^{-N}$ given $B$. Hence
\[
 \frac{R_N}{N}
 =\E_B\left[2^{-N}\sum_{z\text{ counted}}\omega(B,z)\right]
 =2^{-N}\E W_*(B),
\]
which proves \eqref{id}.

Hence $P_N=O(N^2 2^{-N})$ implies $\E W_*(B)=O(N)$ since $R_N\le P_N$.
Conversely this expectation bound and \eqref{rec} give, for
$u_N=2^NP_N/N^2$,
\[
 u_N\le C+o(1)\max(u_{N-1},u_{N-2}).
\]
Once the coefficient is below $1/2$, induction bounds $u_N$ by the
larger of $2C$ and the maximum of the initial terms. Theorem~\ref{short}
transfers the equivalence to signs.
\end{proof}

\section{Separation and size of completion classes}\label{sec:classes}

\subsection{Differences of inverse images}

Put $m=N-1$ and sample $z$ uniformly and independently of $B=A_m$.
For a rule discarding a set $\mathcal D(B)$ of counted columns,
\begin{equation}\label{eq:discard}
 \begin{split}
 \E_B\sum_{z\in\mathcal D(B)}\omega(B,z)
 &=2^m\E_{B,z}\bigl[\omega(B,z)\mathbf1_{\{z\in\mathcal D(B)\}}\bigr]\\
 &\le 2^m\Pr_{B,z}(z\in\mathcal D(B)).
 \end{split}
\end{equation}
This probability already includes the search over competitors. A
column contributes once even if it admits several competitors.

For invertible $B$ and any bit column $z'$ (whether counted or
otherwise) put $w=B^{-1}(z'-z)$,
$S=\supp w$, $s=|S|$. First discard all counted columns on minors in
the exceptional event of Lemma~\ref{excess} with $\delta=1/1000,b=3$,
of probability at most $2^{-3m}$. Since $Bw$ is ternary, on remaining
minors $s\ge m/1000$ implies $m-s<CD_N$.

Next discard any counted $z$ admitting a competitor with
$9\le s<m/1000$. Specify $S$, a set $I$ of $s$ rows making $B_{I,S}$
invertible and $(z'-z)_I$. Such rows exist since $B$ has full rank.
For a fixed choice, expose just the block and set
$w_S=B_{I,S}^{-1}(z'-z)_I$, rejecting singular blocks and solutions
with a zero coordinate on $S$. We can drop the invertibility
condition on the full $B$ for the remaining tests. Each
$i\notin S\cup I$ requires $z_i+B_{i,S}w_S\in\bits$.
These tests use disjoint fresh bits even after reflection, each with
$s+1$ nonzero coefficients. Each test allows two values of the sum. Thus the probability
for this $s$ is at most
\begin{equation}\label{eq:middle}
 \binom ms^2 3^s(2p_{s+1})^{m-2s}.
\end{equation}
For $s<100$ the prefactor is polynomial and $2p_{s+1}\le504/1024<1/2$.
Otherwise the prefactor is at most $2^{0.026m}$ and
$2p_{s+1}\le2/\sqrt{51}$. The sum is $2^{-m-\Omega(m)}$.
Define the distance of two inverse images to be the size of the
support of their difference. Among remaining columns, distance at most
eight is transitive. Indeed, the triangle inequality gives distance
at most sixteen, and for large $m$ the preceding removal excludes
distances from nine to sixteen. Distinct equivalence classes are
therefore separated by distance greater than $m-CD_N$.

\subsection{Large classes}

Finally discard classes of size at least $k=\lceil3\log N\rceil+2$.
For $z$ in such a class choose $k$ members including $z$. Their
inverse-image differences from $v$ form a set $\mathcal W$ of size
$k$ containing zero. Each difference has support size at most eight
and entries from a fixed finite set. Indeed, as in \eqref{eq:middle},
the restriction of a nonzero difference to its support has the form
$C^{-1}u$ for an
invertible bit square $C$ of order at most eight and a ternary vector
$u$ of that order. This gives $O(m^8)$ possibilities per difference
and $2^{O(\log^2 N)}$ choices of $\mathcal W$.

Fix a choice with support union $U$ and span dimension $r$. Each
$i\notin U$ requires $z_i+bw_U\in\bits$ for every $w\in\mathcal W$,
where $b=B_{i,U}$. Over $b$, let $q_0$ be the probability all increments
vanish and $q_{\mathrm{bad}}$ the probability neither bit works.
Both bits work precisely when all increments vanish.
This imposes $r$ independent linear equations on $b$. Thus the row probability is
\[
 (1+q_0-q_{\mathrm{bad}})/2,\qquad q_0\le 2^{-r}
\]
by codimension. We bound it by $(1+N^{-2})/2$. This holds immediately
for $r\ge2\log N$. For $r<16$, projection onto $r$ suitable coordinates
is injective on the span, giving bounded size by finiteness of the
entry set, impossible for large $N$.

If $16\le r<2\log N$, some pair difference lies outside
$\{\pm e_i,e_i-e_j:i\ne j\}$. Otherwise append to each vector minus
its coordinate sum. This injective linear map takes every nonzero
difference to a directed difference of unit vectors. As zero belongs,
each nonzero member becomes $e_i-e_j$. Any two must share their first
or their second index for their difference to have this form. If two
share their first index, a third must share it to match both, and
likewise for the second. Hence all share one index in the same position
and are independent by their distinct other indices. This contradicts
$k>r+1$.

For the offending pair some bit pattern on their at most sixteen
positions gives a nonternary difference of increments. Otherwise
singleton sums force ternary entries and pairs allow at most one of
each sign. Thus $q_{\mathrm{bad}}\ge2^{-16}\ge q_0$, proving the row bound.

The exterior tests are independent for fixed $\mathcal W$. Add a fair
independent corner $a$. For a counted column in such a class it agrees with
the unique completing corner with probability $1/2$, giving a full
endpoint. For each fixed $\mathcal W$, let $\mathcal T$ denote the event that
all the exterior row tests hold. The tests are measurable given the
columns in $U$ and the last column of the bordered square. Denote these
columns by $\mathcal C$ and let $\mathcal F$ be the event that the
bordered square is a full endpoint. Since $|U|\le8k$,
Lemma~\ref{endpoint} gives
\begin{align*}
 \Pr(\mathcal T\cap\mathcal F)
 &=\E\!\left[\mathbf1_{\mathcal T}
       \Pr(\mathcal F\mid\mathcal C)\right]\\
 &\le 2^{-\Omega(g)}\Pr(\mathcal T).
\end{align*}
We used independence of the row tests only to bound the unconditional
probability of $\mathcal T$. Including the corner factor and all choices bounds this
discard probability by
\[
 2^{1+O(\log^2 N)}\left(\frac{1+N^{-2}}2\right)^{m-8k}2^{-\Omega(g)}
 =2^{-m-\Omega(g)}.
\]
By \eqref{eq:discard} the total expected weight removed is at most
\[
 2^m(2^{-3m}+2^{-m-\Omega(m)}+2^{-m-\Omega(g)})=2^{-\Omega(g)}.
\]
This completes the proof of Theorem~\ref{weight}.

\section{Discussion and open problems}\label{sec:open}

The unrestricted bound $\Pr(\det M_n=0)=O(n^2 2^{-n})$ remains
open. By Theorem~\ref{weight} the missing estimate is
$\E W_*(B)=O(N)$. Let $K_N(B)$ count the surviving classes,
taking it to be zero on singular or discarded minors. We have
\[
 \E W_*(B)\le (\lceil3\log N\rceil+1)\E K_N(B)+2^{-\Omega(g)}.
\]
Thus $\E K_N(B)=O(N/\log N)$ would suffice. The separation is in
the real coordinates of $B^{-1}z$. It places no corresponding
Hamming distance requirement on the binary strings $z$, and the
class size bound alone gives no estimate of this expectation.

The weighting argument does give a bound for one restricted count.
Replace retention by membership in the family of full endpoints with
at least $C_{b,h}D$ disjoint relations of length at most $h$.
Keep the conditions on $v$ and $a$. Since this family is also
permutation invariant, the same allocation as in \eqref{id} and
Theorem~\ref{short} give expected total weight at most $2^{(1-b)N}/N$.
For $h=2$ this covers full endpoints with at most
$N-\lceil2C_{b,2}D\rceil$ distinct absolute coordinate values.

There is also a sufficient condition involving two specified matrices.
Let $q_{N,t}$ be the probability that $A_N$ and the matrix obtained
by flipping its first $t$ diagonal bits are both retained.
For $1\le t<N/2$ their generators agree on fewer than $t+C_0D$
coordinates under every nonzero rescaling. In fact $q_{N,1}=0$.
If $Ax=0$ and $(A+\Delta)y=0$, symmetry gives $x\tr\Delta y=0$,
impossible for a single changed diagonal entry and full support.

\begin{proposition}\label{prop:test}
The upper bound $P_N=O(N^2 2^{-N})$ follows if
\begin{equation}\label{eq:pairtest}
 2^{N-1}\sum_{2\le t<N/2}\binom Nt q_{N,t}=O(N^3).
\end{equation}
\end{proposition}

\begin{proof}
Fix the strict upper triangle. Form a graph on the $L$ retained
diagonals, joining two at Hamming distance less than $N/2$.
Let $e$ be its edge count. An independent set has size at most
$2N$. Indeed, map its $k>0$ diagonals to sign vectors divided by
$\sqrt N$. Their Gram matrix $G$ has unit diagonal and off-diagonal
entries in $[-1,0]$. Since the sum of all entries is a squared norm,
\[
 \sum_{i,j}G_{ij}^2\le k-\sum_{i\ne j}G_{ij}\le 2k .
\]
Cauchy--Schwarz on the at most $N$ nonzero eigenvalues gives
$k^2\le2Nk$.

In a uniformly random ordering, the vertices preceding all their
neighbours form an independent set. For $L>0$ its expected size is
$\sum_v(1+\deg v)^{-1}\ge L^2/(L+2e)$. Hence
$L^2\le2N(L+2e)$, also for $L=0$. Averaging over the strict upper triangle gives
\[
 (\E L)^2\le 2N(\E L+2\E e),\qquad \E L=2^N R_N .
\]
Count oriented edges by the initial diagonal and the set of changed
coordinates. Permutation invariance and $q_{N,1}=0$ show that
$\E e$ equals the left side of \eqref{eq:pairtest}.
Thus \eqref{eq:pairtest} implies $\E L=O(N^2)$, and the conclusion
follows from Theorem~\ref{weight}.
\end{proof}

The matrices in Proposition~\ref{prop:test} share every off-diagonal entry.
The diagonal exclusion gives a restriction on their generators but
supplies no product estimate for these joint probabilities. A bound of
order $N^3$ for each individual distance contribution in
\eqref{eq:pairtest} could lose a factor of order $N$ upon summation.
Conversely, a single distance contribution growing faster than $N^3$
along a subsequence would rule out this sufficient condition while
leaving the original upper bound undecided.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}